\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks
\title{Seven directions illuminate every complex convex body in $\mathbb C^2$}
\author{}\date{}
\begin{document}\maketitle
A complex convex body is a compact convex set with nonempty interior invariant under multiplication by every scalar of modulus one. A direction $d$ illuminates $x\in\partial K$ if $x+td\in\operatorname{int}K$ for some $t>0$. Let $H_2^{\mathbb C}$ be the supremum over these bodies of the minimum number of illuminating directions.
Here and below \(B\) denotes the complex Euclidean unit ball. The real
John ellipsoid of \(K\) is invariant under scalar rotations, by uniqueness.
Consequently a complex-linear change of variables makes it \(B\).
At a unit contact \(u\), \(K\) satisfies \(|\langle u,x\rangle|\le1\),
since its real supporting inequality holds after every scalar rotation.
Averaging the real John decomposition under scalar rotations gives
\[
 I_n=\sum_j c_j u_j u_j^*,\qquad c_j>0,\qquad \sum_j c_j=n .
\]
In particular \(B\subset K\subset\sqrt n\,B\). To see the averaging factor,
on the real plane \(\mathbb C u\) the average of the real matrices of
projection onto \(\mathbb R e^{it}u\) is one half of the identity on that
plane. We use Hermitian products linear in the second variable.
For reference, \(-d\) illuminates \(x\) precisely when
\(\operatorname{Re} f(d)>0\) for every complex linear \(f\) norming \(x\),
i.e. \(f(x)=1\) and \(|f|\le1\) on \(K\). The real parts of these
\(f\)'s are exactly the normalized real supports at \(x\), by balancedness.
The criterion follows from separation, or from the one-sided derivative of
the norm.

\section{The sharp bound in complex dimension two}
\label{sec:two}

\begin{theorem}\label{thm:two}
Every complex convex body in \(\mathbb C^2\) can be illuminated by seven
directions. In particular \(H_2^{\mathbb C}=7\).
\end{theorem}

The proof uses John's contact directions to select between two explicit
sets of seven vectors. One finite covering calculation is certified by
an exhaustive integer-arithmetic program. The theorem concerns the maximum
value of the illumination number. The classification of the bodies
attaining it is a further question.

\paragraph{A sufficient condition for illumination.}
Assume the John ellipsoid is the Euclidean ball. Write a boundary point
as \(x=ru\), where \(\|u\|_2=1\) and \(r\ge1\). A norming complex
functional at \(x\) has the form
\(f(y)=\langle u/r+w,y\rangle\), where
\(w\perp_{\mathbb C} u\) and \(\|w\|_2\le\sqrt{1-r^{-2}}\).
Indeed \(f(ru)=1\) and \(\|f\|_2\le1\) since \(B\subset K\).
It follows that \(-v\) illuminates \(x\) whenever
\begin{equation}
 \operatorname{Re}\langle u,v\rangle>
 \sqrt{r^2-1}\,|\det(u,v)|.
 \label{eq:two-cone}
\end{equation}
Here \(|\det(u,v)|\) equals the length of the component of \(v\)
orthogonal to the complex line \(\mathbb Cu\).

\paragraph{The contact directions on the two-sphere.}
For a unit vector \(u=(u_1,u_2)\) put
\[
 p(u)=(2\operatorname{Re}(\overline u_1u_2),
       2\operatorname{Im}(\overline u_1u_2),|u_1|^2-|u_2|^2)\in S^2.
\]
The rank-one projector identity gives
\(2|\langle u,v\rangle|^2=1+p(u)\cdot p(v)\) for unit vectors.
The John decomposition above gives a probability
distribution on contact directions with average projector \(I_2/2\).
Thus zero belongs to their convex hull on the two-sphere. By
Carath\'eodory's theorem we can select at most four such sphere points
\(v_i\) with \(0\in T=\operatorname{conv}\{v_i\}\).
Use a minimal choice, so its barycentric weights are positive and
the vertices are affinely independent. Each contact supplies
\(r^2(1+p(u)\cdot v_i)\le2\). Consequently, with \(h_T\) the support
function of \(T\),
\begin{equation}
 \sqrt{r^2-1}\le
 \sqrt{\frac{1-h_T(p(u))}{1+h_T(p(u))}} .
 \label{eq:two-radius}
\end{equation}
Choosing a complex orthonormal basis allows any prescribed sphere axis
to be the third coordinate: take a unit vector on its projective line
and an orthogonal complement.

\begin{lemma}\label{lem:tri-chord}
The convex hull of three points on the unit circle that contains its
center contains a segment \([-e/\sqrt3,e/\sqrt3]\) for a unit vector \(e\).
\end{lemma}
\begin{proof}
If two points are antipodal their diameter suffices. Otherwise write
\(a w_1+b w_2+c w_3=0\), where \(a+b+c=1\) and \(a\ge b\ge c>0\).
Put \(q=a w_1-b w_2+(b-a)w_3\). These three coefficients sum to zero
and their absolute values are at most \(a,b,c\) respectively:
\(a\le b+c\) by the triangle inequality. Adding or subtracting them
from the original weights shows that both \(q\) and \(-q\) belong to
the triangle. If \(\gamma\) is the angle between \(w_1\) and \(w_2\),
then \(\cos\gamma=(c^2-a^2-b^2)/(2ab)\le-1/2\).
Also \(w_3\cdot(w_1-w_2)=-(a-b)(1-\cos\gamma)/c\le0\).
Taking the projection of \(q\) onto the unit vector parallel to
\(w_1-w_2\) gives
\(\|q\|\ge(a+b)\sin(\gamma/2)\ge1/\sqrt3\).
\end{proof}

\paragraph{Two lower bounds on the support function.}
Let \(D=3/100\), \(c=577/1000\) and
\(d=\min_{p\in S^2}h_T(p)\). If \(d\le D\), we claim that an axis
can be chosen so that, with \(z\) the third coordinate of \(p\),
\begin{equation}
 h_T(p)\ \ge\ L_0(z):=
 \max\left\{\frac{c|z|}{1+\sqrt{1-z^2}},
                  c|z|-D\sqrt{1-z^2}\right\}.
 \label{eq:two-small}
\end{equation}
For a tetrahedron, the ball of radius \(d\) about zero touches a facet
with unit outer normal \(m\) at \(dm\). This follows by representing the
tetrahedron as the intersection of its facet halfspaces and minimizing their
distances from zero. The vertices of that facet lie on a circle of radius
\(\sqrt{1-d^2}\) centered at \(dm\), and the triangle contains \(dm\).
Lemma~\ref{lem:tri-chord} supplies a unit vector \(e\perp m\) such that
\(dm\pm e\sqrt{(1-d^2)/3}\) both belong to \(T\).
In particular \(dm\pm ce\in T\), since
\(3c^2<1-D^2\). For \(z=p\cdot e\), this gives
\[
 h_T(p)\ge\max\{d, c|z|-d\sqrt{1-z^2}\}.
\]
The maximum is at least \(c|z|/(1+\sqrt{1-z^2})\), and the second
term is at least \(c|z|-D\sqrt{1-z^2}\).
For a triangle \(T\), its affine plane contains zero, and the same
argument uses its actual circumcircle with \(d=0\). For a segment
\(T\), its unit endpoints are antipodal and its own axis suffices.

If \(d\ge D\), take as axis a contact \(e=v_j\) of largest barycentric
weight \(a\ge1/4\). The convex combination of the remaining contacts
with their weights renormalized is \(-a e/(1-a)\). Thus both \(e\) and
\(-e/3\) belong to \(T\), giving
\begin{equation}
 h_T(p)\ \ge\ L_1(z):=\max\{D,z,-z/3\},\qquad z=p\cdot e .
 \label{eq:two-large}
\end{equation}

\paragraph{The finite covering calculation.}
Use the associated complex orthonormal coordinates in each case. The
following lemma is the computational step. Its exact certificate is the
accompanying file \texttt{verify\_two.py}. Its directions have integer real
and imaginary parts, obtained by rounding each coordinate of
\(10^6(\zeta^{2j},s\zeta^{3j})\), \(0\le j<7\), with
\(\zeta=\exp(2\pi i/7)\). The integers, given literally in the certificate,
specify the direction sets.

\begin{lemma}\label{lem:two-finite}
For \(k=0,1\), use the corresponding set of seven directions with
\(s=1\) or \(s=121/100\), respectively. For every complex Euclidean
unit vector \(u\), at least one vector \(v\) in that set satisfies
\[
 \operatorname{Re}\langle u,v\rangle>
 \sqrt{\frac{1-L_k(z)}{1+L_k(z)}}\,|\det(u,v)|,
 \qquad z=|u_1|^2-|u_2|^2 .
\]
\end{lemma}

\begin{proof}[Exact finite verification of Lemma~\ref{lem:two-finite}]
The certificate covers the projective coordinate by the two
charts \((1,w)\) and \((w,1)\), \(|w|\le1\). It covers the scalar phase by
\(\pm(1+it)^2/(1+t^2)\), \(-1\le t\le1\).
After homogeneity cancels the normalization, this leaves the three real
parameters \(\operatorname{Re}w,\operatorname{Im}w,t\). The program
subdivides a cube into eight children until it either lies outside the
projective chart or a single direction is certified by a strict inequality
throughout the cube. The certificate evaluates rational bounds with integer
arithmetic. Its full chart domains retain all seven directions, including
the small changes in the coordinates arising from rounding.

For completeness, write the center of a dyadic cube as
\((X,Y,T)/N\) and its half-side as \(1/N\). Its coordinates represent
\(w\) and \(t\). Interchanging the components of each direction handles
the second chart. Set
\[
 M=\min\{N^2,(|X|+1)^2+(|Y|+1)^2\},\quad
 B_0=N^2+M,\quad Z=N^2-M,\quad
 S=\min\{B_0,2N\lceil\sqrt M\rceil\}.
\]
On the part of the cube in the chart, \(Z/B_0\le |z|\) and
\(S/B_0\ge\sqrt{1-z^2}\), by monotonicity of \(2\sqrt m/(1+m)\)
on \([0,1]\). In the small regime a rational lower bound \(U/V\) for
\(L_0\) is the larger of
\(577Z/[1000(B_0+S)]\) and \((577Z-30S)/(1000B_0)\).
In the large regime take the larger of \(3/100\) and \(Z/B_0\)
(or \(Z/(3B_0)\) in the interchanged chart). Thus the coefficient of
the determinant is at most \(k=\sqrt{(V-U)/(V+U)}\le1\).

For \(v=(a+ib,c'+ib')\), the expression to bound is
\[
 \operatorname{Re}\bigl(\overline{\rho(t)}(v_1+\overline w v_2)\bigr)
       -k|v_2-wv_1|,\qquad
 \rho(t)=\pm(1+it)^2/(1+t^2).
\]
Here \(k\) is held fixed on the cube. Its loss relative to the center is
at most \((2\sqrt2+2\sqrt3)\|v\|_2/N<11{,}000{,}000/N\): the two
occurrences of \(w\) contribute at most \(2\sqrt2\|v\|_2/N\),
\(|\rho'|\le2\), and the center satisfies
\(|v_1+\overline w v_2|\le\sqrt3\|v\|_2\). The last strict numerical
inequality follows for every listed direction from
\(49\|v\|_2^2<11{,}000{,}000^2\).
The script accepts a box if the center's real part, after subtracting
that loss, is positive and its square strictly exceeds the squared
determinant term. Clearing positive denominators makes this test
an integer comparison. Starting from \([-1,1]^3\), the eight runs
terminate at maximum depths \(16,15,15,15\) in the small regime and
\(12,12,13,13\) in the large regime. Within each group the direct
chart precedes the interchanged chart and the positive phase sign
precedes the negative one.
\end{proof}

\paragraph{The same certificate for exact seventh roots.}
The unrounded vectors \((\zeta^{2j},s\zeta^{3j})\) also illuminate after
the same choice of coordinates. Indeed the center test reserves a loss
\(11\cdot10^6/N\), whereas the variation on a box is less than
\(10^7/N\) since \(2\sqrt2+2\sqrt3<6.3\) and
\(\|v\|_2<11\cdot10^6/7\). Every accepted box thus retains a margin
greater than \(10^6/N\) in the unnormalized inequality for its integer
vector. The verifier enforces \(N\le 2^{17}\), so this margin exceeds 7.
For the vector with exact seventh-root coordinates scaled by \(10^6\),
the error in each real coordinate is less than one, hence the Euclidean
error is less than two. The additional check in the program verifies the
coordinate bounds by degree-20 Taylor polynomials on \([0,6\pi/7]\), with
remainder at most \(3^{21}/21!\). On \(|w|\le1\) both the scalar product
and the determinant are Lipschitz in the direction vector with constant at
most \(\sqrt2\). Replacing the integer vector by the exact one therefore
costs less than \(4\sqrt2<7\). Positive rescaling gives the asserted
seventh-root directions.

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Choose the axis and directions corresponding to the applicable bound on
\(h_T\). The right-hand side of \eqref{eq:two-radius} decreases with
\(h_T\). Lemma~\ref{lem:two-finite} now implies \eqref{eq:two-cone}
at each boundary point for one of the seven directions. The lower bound follows below.
\end{proof}

\paragraph{Sharpness for the bidisc.} At $(z,w)$ with $|z|=|w|=1$, a direction $(a,b)$ illuminates precisely when $\operatorname{Re}(\bar z a)<0$ and $\operatorname{Re}(\bar w b)<0$. Given six directions, choose $z$ perpendicular to a nonzero first component; if none exists, all six already fail. Across the signs $z,-z$ at most five first inequalities succeed in total. Choose the sign for which at most two succeed. Each of those directions covers at most an open semicircle of possible $w$. Two open semicircles cannot cover the circle, since one of the two antipodal endpoints of the first lies outside the second. Some $(z,w)$ is therefore missed.

\clearpage\appendix\section{Exact verification program}
Run with Python 3.8 or later, with assertions enabled.
\begingroup\scriptsize
\begin{verbatim}
"""Verify the two seven-direction coverings in complex dimension two.

Run with Python 3.8 or later. All verification uses exact integer arithmetic.
The four coordinates of a direction are Re u1, Im u1, Re u2, Im u2.
"""

from fractions import Fraction
from math import factorial, isqrt


SMALL = (
    (1000000, 0, 1000000, 0),
    (-222521, 974928, -900969, 433884),
    (-900969, -433884, 623490, -781831),
    (623490, -781831, -222521, 974928),
    (623490, 781831, -222521, -974928),
    (-900969, 433884, 623490, 781831),
    (-222521, -974928, -900969, -433884),
)

LARGE = (
    (1000000, 0, 1210000, 0),
    (-222521, 974928, -1090172, 524999),
    (-900969, -433884, 754423, -946016),
    (623490, -781831, -269250, 1179663),
    (623490, 781831, -269250, -1179663),
    (-900969, 433884, 754423, 946016),
    (-222521, -974928, -1090172, -524999),
)


def support_lower_bound(m, n, swapped, small):
    """Return numerator and positive denominator of a lower bound for h."""
    n2 = n*n
    b = n2+m
    z = n2-m  # z/b <= absolute Bloch height on the entire clipped box
    if not small:
        divisor = 3*b if swapped else b
        return (z, divisor) if 100*z > 3*divisor else (3, 100)

    # The transverse Bloch radius is at most s/b. On 0 <= m/n^2 <= 1,
    # the function 2 sqrt(r)/(1+r) is increasing.
    sqrt_up = isqrt(m)
    if sqrt_up*sqrt_up < m:
        sqrt_up += 1
    s = min(b, 2*n*sqrt_up)
    lower1, denom1 = 577*z, 1000*(b+s)
    lower2, denom2 = 577*z - 30*s, 1000*b
    if lower1*denom2 >= lower2*denom1:
        return lower1, denom1
    return lower2, denom2


def verify_chart(swapped, sign, small):
    directions = [u[2:] + u[:2] if swapped else u
                  for u in (SMALL if small else LARGE)]
    # The bound (2 sqrt(2) + 2 sqrt(3)) ||u|| < 11,000,000
    # follows from 2 sqrt(2) + 2 sqrt(3) < 7 and this check.
    assert all(49 * sum(t*t for t in u) < 11000000**2 for u in directions)
    counts = []

    def visit(x, y, t, n, depth):
        if depth == len(counts):
            counts.append(0)
        counts[depth] += 1
        n2 = n*n
        # A projective chart uses |z| <= 1. Exclude boxes disjoint from it.
        if max(abs(x)-1, 0)**2 + max(abs(y)-1, 0)**2 > n2:
            return
        # m/n2 bounds |z|^2 on the part of the box inside the chart.
        m = min(n2, (abs(x)+1)**2 + (abs(y)+1)**2)
        u, v = support_lower_bound(m, n, swapped, small)
        numerator, denominator = v-u, v+u
        r = n2 + t*t
        for a, b, c, d in directions:
            real = n*a + x*c + y*d
            imag = n*b + x*d - y*c
            det_real = n*c - x*a + y*b
            det_imag = n*d - x*b - y*a
            h = sign*((n2-t*t)*real + 2*n*t*imag) - 11000000*r
            if h > 0 and h*h*denominator > r*r*(det_real**2+det_imag**2)*numerator:
                return
        if depth >= 17:
            raise RuntimeError(f"Uncertified box: {(x,y,t,n)}")
        for i in (-1, 1):
            for j in (-1, 1):
                for k in (-1, 1):
                    visit(2*x+i, 2*y+j, 2*t+k, 2*n, depth+1)

    visit(0, 0, 0, 1, 0)
    return counts


def check_phase_approximation():
    """Verify a coordinate error of at most one in the scaled phase vectors."""
    pi_lo = Fraction(314159265358, 100000000000)
    pi_hi = Fraction(314159265360, 100000000000)
    error = Fraction(3**21, factorial(21))

    def enclosure(j, imaginary):
        if j > 3:
            lo, hi = enclosure(7-j, imaginary)
            return (-hi, -lo) if imaginary else (lo, hi)
        lo_arg, hi_arg = 2*j*pi_lo/7, 2*j*pi_hi/7
        low, high = -error, error
        for k in range(int(imaginary), 21, 2):
            a = lo_arg**k / factorial(k)
            b = hi_arg**k / factorial(k)
            if ((k-int(imaginary))//2) % 2:
                low -= b
                high -= a
            else:
                low += a
                high += b
        return low, high

    for rows, scale in ((SMALL, 1000000), (LARGE, 1210000)):
        for j, row in enumerate(rows):
            for i, rounded in enumerate(row):
                phase = (2 if i < 2 else 3)*j % 7
                factor = 1000000 if i < 2 else scale
                lo, hi = enclosure(phase, bool(i % 2))
                assert rounded-1 < factor*lo <= factor*hi < rounded+1


if __name__ == "__main__":
    check_phase_approximation()
    for small in (True, False):
        for swapped in (False, True):
            for sign in (1, -1):
                counts = verify_chart(swapped, sign, small)
                print("small =", small, "swapped =", swapped, "phase sign =", sign,
                      "maximum depth =", len(counts)-1, "boxes =", sum(counts))


\end{verbatim}\endgroup\end{document}